\documentclass[11pt,reqno]{amsart}
\usepackage[margin=2.4cm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[final]{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0.0,0.2,0.55}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Height and limit laws for Riordan lattice paths of fixed area},pdfauthor={Ilmar Gahramanov}}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\area}{\operatorname{area}}
\newcommand{\qb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}

\title[Riordan lattice paths of fixed area]{Height and limit laws for Riordan lattice paths of fixed area}
\author[Ilmar Gahramanov]{Ilmar Gahramanov$^{1,2}$}
\makeatletter
\def\@setaddresses{}
\g@addto@macro\@setauthors{%
  \par\vspace{6pt}%
  {\centering\normalfont\small
   $^{1}$Department of Physics, Bo\u{g}azi\c{c}i University, 34342 Bebek, Istanbul, T\"urkiye\par
   \vspace{2pt}%
   $^{2}$Department of Mathematics, Khazar University, 41 Mehseti St., AZ1096 Baku, Azerbaijan\par
   \vspace{6pt}%
   E-mail: {\hypersetup{urlcolor=black}\href{mailto:ilmar.gahramanov@bogazici.edu.tr}{\texttt{ilmar.gahramanov@bogazici.edu.tr}}}\par}%
}
\makeatother

\subjclass[2020]{Primary 05A16, 60C05; Secondary 05A15, 60G70, 33D15, 82B41}
\keywords{Lattice path, Motzkin path, Riordan path, area statistic, fixed-area ensemble, height, limit law, $q$-series, continued fraction, staircase polygon}

\begin{document}

\begin{abstract}
We study the maximum height $H_n$ of a uniformly chosen Riordan path of area $n$.
Riordan paths are Motzkin paths without horizontal steps on the axis. Using the
continued fraction for the area generating function, we obtain an exact product for
the height tail of a primitive component. This gives the approximation
$\mathbb P(H_n\le k)=\exp(-\Lambda n q_0^{(k+1)^2})+o(1)$, uniformly over nonnegative
integer thresholds $k$, with explicit constants $q_0$ and $\Lambda$. The height is
concentrated on two explicit adjacent integers of order $\sqrt{\log n}$, and the
probabilities of the two heights have nontrivial limits along suitable subsequences.
We also obtain exponential counting asymptotics, a signed partition recurrence and
a joint Gaussian law for the numbers of returns, horizontal steps and up steps.
\end{abstract}

\maketitle

\section{Introduction}

Area-weighted lattice paths appear in models of directed polymers and vesicles
\cite{OP12,PB95,Poly22}, in exclusion statistics \cite{Gan25,GOP22,OP21}, and in
lattice-path formulations of knot invariants
\cite{KRSS19,PSS18,SS25,DS24,DP26,JTY24,Stosic24,KN25}. Motzkin paths also label
conserved quantities in certain integrable Hamiltonian systems
\cite{GM20,AM26,Mul23}.

Most of the probabilistic results in this area concern paths of fixed length, or polygons
of fixed perimeter, where the area is a random variable with an Airy-type limit law
\cite{Richard09}. Here we fix the area and choose a path uniformly at random. Recall that a \emph{Motzkin path} of
length $n$ runs from $(0,0)$ to $(n,0)$ with steps $U=(1,1)$, $D=(1,-1)$ and $H=(1,0)$
and never passes below the $x$-axis. A \emph{Riordan path} is a Motzkin path with no
horizontal steps on the axis, and a \emph{Dyck path} has no horizontal steps at all. A
horizontal step on the axis does not change the area, so the Riordan condition is exactly
what is needed for the number $r_n$ of paths of area $n$ to be finite. One has
$r_n=1,2,4,9,20,45,101,\dots$ for $n=1,2,\dots$.

A Riordan path of large area is a long sequence
of small \emph{primitive} components, i.e.\ of pieces between consecutive returns to the
axis. The largest of their heights is the height $H_n$ of the full path. We
show (Theorem~\ref{thm:height}) that
\begin{equation}\label{eq:intro-height}
\sup_{k\in\mathbb Z_{\ge0}}\left|\mathbb P(H_n\le k)-\exp\!\left(-\Lambda n\,q_0^{(k+1)^2}\right)\right|
\longrightarrow0\qquad(n\to\infty),
\end{equation}
with an explicit constant $\Lambda=3.9586573854\ldots$, and that
\[
\mathbb P\bigl(H_n\in\{m_n-1,m_n\}\bigr)\longrightarrow1,\qquad
m_n=\left\lfloor\sqrt{\frac{\log(\Lambda n)}{\log(1/q_0)}}+\frac12\right\rfloor
\]
(Corollary~\ref{cor:two-heights}). The smallest path of height
$k+1$ is the pyramid $U^{k+1}D^{k+1}$ of area $(k+1)^2$, so a component of height larger
than $k$ has probability of order $q_0^{(k+1)^2}$, and the height is determined by the
balance between this probability and the number of components, which is of order $n$. The
proof is based on the exact product formula \eqref{eq:tau}. Corollary~\ref{cor:two-heights}
also describes how the probability splits between the two heights near a transition.

The number of paths satisfies
\[
r_n=Cq_0^{-n}\bigl(1+O(\theta^n)\bigr),\qquad
q_0=0.4441165\ldots,\quad C=0.3431582\ldots,
\]
with $0<\theta<1$. The numbers of returns, horizontal steps and up steps satisfy a
joint Gaussian limit law with explicit means and covariance
(Corollary~\ref{cor:joint}).

The area generating function of primitive Riordan paths is a specialization of the
staircase-polygon generating function. Its functional equation, linearisation and ratio
of $q$-series go back to Prellberg and Brak \cite{PB95}, Owczarek and
Prellberg \cite{OP09,OP10,OP19} and Polychronakos \cite{Poly22}. We recall these results
in Section~\ref{sec:fe} in a uniform notation and give the precise dictionary. Gaussian
limit laws at fixed area are known for staircase polygons \cite{Richard09,FS09} and for
locally restricted compositions \cite{BC05,BC09}. The latter include the positive height
sequences of primitive Riordan paths, for which the largest part has order
$\sqrt{\log n}$. The concentration of maxima of
discrete random variables on two adjacent integers is a known phenomenon as well
\cite{Anderson70,Seth03,Ott20}. What we add is the exact tail formula with its constant,
the approximation \eqref{eq:intro-height}, which is uniform in $k$ under the fixed-area
conditioning, and the explicit identification of the two heights. As by-products we
obtain the constants of the Gaussian laws and a linear recurrence for $r_n$ whose
coefficients are signed counts of partitions into distinct parts
(Theorem~\ref{thm:rrec}).

The rest of the paper is organized as follows. In Section~\ref{sec:def} we fix the
notation. In Section~\ref{sec:fe} we recall the functional equation, the continued
fraction and the closed form of the generating function, and compare them with the
literature. In Section~\ref{sec:asym} we derive the asymptotics of $r_n$ and the partition
recurrence. In Section~\ref{sec:limit} we study the limit laws of the additive statistics
and of the height. The proof of the height theorem is given in
Appendix~\ref{app:proof}, and explicit formulas for the area polynomials are collected in
Appendices~\ref{app:poly} and~\ref{app:profile}.\footnote{Finite checks compare the
polynomial recurrence and profile formula with direct enumeration through area $16$, and
the partition recurrence with step-by-step counts through area $1500$. The Gaussian
constants were evaluated independently and compared with exact moments at area $300$; the
height probabilities in Table~\ref{tab:height} were also recomputed from exact counts.
These checks complement the proofs below.}

\section{Riordan paths and area polynomials}\label{sec:def}

In this section we fix the notation and state the problem. We assign the weight $x$ to
each up step and the weight $y$ to each horizontal step. A step from height $h$ to height $h'$ contributes $(h+h')/2$
to the area, i.e.\ an up or down step between heights $h$ and $h+1$ contributes
$h+\tfrac12$, while a horizontal step at height $h$ contributes $h$. The total area is an integer, since the numbers of up and down steps are equal. Every allowed step
contributes at least $\tfrac12$, so a Riordan path of area $n$ has length at most $2n$,
and in particular there are only finitely many such paths. Summing the contributions of
the two endpoints of each step one also finds
\begin{equation}\label{eq:vertex}
\area(P)=\sum_{h\ge1}h\,t_h,
\end{equation}
where $t_h$ is the number of interior vertices of $P$ at height $h$. Thus the area is the sum of the heights of the interior vertices.\footnote{This is the reason
for excluding horizontal steps on the axis: a Motzkin path may contain arbitrarily many
of them without changing the area.} For $n\ge1$ we define
\begin{equation}
S_n(x,y)=\sum_{\area(P)=n}x^{\#U(P)}\,y^{\#H(P)},\qquad S_0=1,
\end{equation}
where the sum runs over Riordan paths of area $n$, and $\#U(P)$ and $\#H(P)$ stand for the
numbers of up and horizontal steps of $P$. A path with $i$ up steps and $j$ horizontal
steps has weight $x^iy^j$ and length $2i+j$. One can easily compute the first polynomials,
\begin{gather*}
S_1=x,\qquad S_2=x^2+xy,\qquad S_3=x^3+2x^2y+xy^2,\qquad S_4=x^4+3x^3y+3x^2y^2+xy^3+x^2,\\
S_5=x^5+4x^4y+6x^3y^2+4x^2y^3+xy^4+2x^3+2x^2y,
\end{gather*}
and $S_6,\dots,S_{10}$ are listed in Appendix~\ref{app:poly}. For instance, the path
$UHUDD$ in Figure~\ref{fig:path} has area $5$ and weight $x^2y$; it is one of the two
paths giving the term $2x^2y$ of $S_5$. The numbers $r_n=S_n(1,1)$ of Riordan paths of
area $n$ are, starting at $n=1$,
\begin{equation}\label{eq:rn}
1,\ 2,\ 4,\ 9,\ 20,\ 45,\ 101,\ 227,\ 511,\ 1150,\ 2589,\ 5829,\ 13124,\ 29550,\ \dots
\end{equation}
with $r_0=1$. We denote the generating function by
$F(x,y;q)=\sum_{n\ge0}S_n(x,y)q^n$, and we use the standard notation
\[
(a;q)_n=(1-a)(1-aq)\cdots(1-aq^{n-1}),\qquad (a;q)_\infty=\prod_{j\ge0}(1-aq^j),
\]
with $(a;q)_0=1$ and $|q|<1$. For Dyck paths the numbers $S_n(1,0)$, $n\ge1$, are $1,1,1,2,3,4,6,9,\dots$; this is
the sequence A143951 of \cite{OEIS}.\footnote{Enumeration at fixed area differs from the total
area of all paths of a fixed length, which was studied in \cite{Bu23,Merlini03}.}

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=0.7]
  \draw[gray!25,very thin] (0,0) grid (5,2);
  \fill[blue!12] (0,0)--(1,1)--(2,1)--(3,2)--(4,1)--(5,0)--cycle;
  \draw[->,gray] (-0.3,0)--(5.6,0); \draw[->,gray] (0,-0.3)--(0,2.6);
  \draw[very thick,blue] (0,0)--(1,1)--(2,1)--(3,2)--(4,1)--(5,0);
  \foreach \p in {(0,0),(1,1),(2,1),(3,2),(4,1),(5,0)} \fill \p circle (2pt);
  \node[above] at (0.4,0.6) {$U$}; \node[above] at (1.5,1) {$H$}; \node[above] at (2.4,1.6) {$U$};
  \node[above] at (3.6,1.6) {$D$}; \node[above] at (4.6,0.6) {$D$};
\end{tikzpicture}
\caption{The path $UHUDD$, of area $\tfrac12+1+\tfrac32+\tfrac32+\tfrac12=5$.}
\label{fig:path}
\end{figure}

\section{The generating function}\label{sec:fe}

In this section we recall the functional equation, the continued fraction and the
closed form of $F$. These results are not new: as
explained in Sections~\ref{sec:staircase} and~\ref{sec:comparison}, they are elementary
transforms of the results of Prellberg and Brak \cite{PB95}, Owczarek and Prellberg
\cite{OP09,OP10,OP19} and Polychronakos \cite{Poly22}. We include short derivations in
order to keep the paper self-contained and to fix the notation needed in
Sections~\ref{sec:asym} and~\ref{sec:limit}.

\subsection{The functional equation}
If one lifts a path by one level, every step gains area $1$, so the area
increases by the length of the path. Since a path of weight $x^iy^j$ has length $2i+j$,
the lift is represented by the substitution $x\mapsto xq^2$, $y\mapsto yq$. In what
follows we write $F^{\uparrow}=F(xq^2,yq;q)$.

\begin{theorem}\label{thm:fe}
The generating function satisfies
\begin{equation}\label{eq:fe}
F-1=q\,F^{\uparrow}\big[(x+y)F-y\big].
\end{equation}
For $x\ne0$ this can be rearranged as
\[
F(xq^2,yq;q)=\frac{F(x,y;q)-1}{q\,[(x+y)F(x,y;q)-y]},
\]
with the factor $q$ cancelled formally. At $x=0$ one has $F=1$, and the undivided
identity remains valid.
\end{theorem}

\begin{proof}
A nonempty Riordan path starts with $U$. We read it up to the first subsequent step
which either returns to the axis or is horizontal at height $1$. The segment $\hat R$ in
between is a Riordan path lifted by one level and contributes $F^\uparrow$. If the
distinguished step is $D$, one has $P=U\hat RDP'$ with an arbitrary Riordan path $P'$,
which contributes $xqF^\uparrow F$. If the distinguished step is $H$, one has
$P=U\hat RHW$, and removing $\hat RH$ leaves the nonempty Riordan path $UW$; this case
contributes $yqF^\uparrow(F-1)$. Adding the two contributions one obtains \eqref{eq:fe}.
\end{proof}

For nonzero $x$, \eqref{eq:fe} is an equation of $q$-Riccati type: the lifted function
$F^\uparrow$ is a linear fractional transform of $F$. For $y=0$ it reduces to the
equation $F=1+xqF(xq^2)F$ for Dyck paths counted by area, which goes back to Flajolet
\cite{Flajolet80}, see also \cite{OP12,FS09}. Nonlinear $q$-functional equations of this
type for directed cluster models were studied systematically by Prellberg and Brak
\cite{PB95}, and the Motzkin case with boundary weights was treated by Owczarek and
Prellberg \cite{OP09,OP10,OP19} and by Polychronakos \cite{Poly22}.

Extracting the coefficient of $q^n$ in \eqref{eq:fe} one obtains the following recurrence
for the area polynomials,
\begin{equation}\label{eq:rec}
S_n=[t^{\,n-1}]\Big(\sum_{m<n}t^m\,S_m(xt^2,yt)\Big)\Big((x+y)\sum_{p<n}t^p\,S_p(x,y)-y\Big),
\qquad n\ge1 .
\end{equation}
The recurrence \eqref{eq:rec} does not close on the numbers $r_n$ alone, since the lift
requires the information about the length. A scalar recurrence for $r_n$ will be given in
Theorem~\ref{thm:rrec}.

\subsection{Relation to staircase polygons}\label{sec:staircase}
Here we relate \eqref{eq:fe} to the known results on staircase
polygons. Let
\[
G(x,y;q)=1-\frac1{F(x,y;q)}
\]
be the generating function of primitive Riordan paths, i.e.\ of the paths which touch the
axis only at their endpoints. A primitive path has the form $UWD$, where $W$ is a Motzkin
path based at height one, and such a path $W$ is a sequence of horizontal steps at height
one and of lifted primitive paths. Therefore
\begin{equation}\label{eq:Gfe}
G(x,y;q)=\frac{xq}{1-yq-G(xq^2,yq;q)},
\end{equation}
which is equivalent to \eqref{eq:fe}. On the other hand, let $S(a,b;q)$ be the generating
function of staircase polygons, where $a$ and $b$ mark the horizontal and the vertical
half-perimeter and $q$ marks the area. It satisfies the functional equation of Prellberg
and Brak \cite[Eq.~(3.14)]{PB95},
\begin{equation}\label{eq:PB}
S(a,b;q)=\bigl[S(qa,b;q)+qa\bigr]\bigl[b+S(a,b;q)\bigr].
\end{equation}
By the symmetry of $S$ in $a$ and $b$ this can be brought to the form
\[
S(a,b;q)=\frac{abq}{1-q(a+b)-S(aq,bq;q)} .
\]
Comparing with \eqref{eq:Gfe} one obtains the following dictionary,
\begin{equation}\label{eq:dictionary}
G(ab,a+b;q)=S(a,b;q),\qquad F(ab,a+b;q)=\frac{1}{1-S(a,b;q)} .
\end{equation}
Under this dictionary, a staircase polygon corresponds to a primitive Riordan path
with two colors for its horizontal steps. The numbers of cells on successive diagonals
are the positive interior vertex heights. When the size of a diagonal changes, the
corresponding rise and fall together have weight $ab$. When its size stays the same,
the two possible horizontal steps carry weights $a$ and $b$. The sum of the horizontal
and vertical half-perimeters is the path length, and the area is given by
\eqref{eq:vertex}.

More generally, for sequences of staircase polygons and of single horizontal steps on the
axis, with weight $c$ per component and weight $t(a+b)$ for a step on the axis, the
ordered sequence construction gives $N_{c,t}=1/(1-c\,[S+t(a+b)])$. For $t=1$ this is the
generating function of area-weighted Motzkin paths of \cite[Eq.~(7)]{OP19}; Riordan paths
correspond to $N_{1,0}$ and Motzkin paths to $N_{1,1}=F/(1-yF)$. Thus \eqref{eq:fe} should
be regarded as recalled background.

\subsection{The continued fraction}\label{sec:closed}
For the continued fraction expansion of $F$ we only need the simplest
ingredients of the approach of Flajolet \cite{Flajolet80}. Let $M_h$ be
the generating function of Motzkin paths based at height $h\ge1$, with the area measured
from the $x$-axis. Such a path is a sequence of horizontal steps and excursions above
height $h$, and therefore
$M_h=1/(1-yq^h-xq^{2h+1}M_{h+1})$ and $F=1/(1-xqM_1)$, i.e.
\begin{equation}\label{eq:cf}
F=\cfrac{1}{1-\cfrac{xq}{1-yq-\cfrac{xq^3}{1-yq^2-\cfrac{xq^5}{1-yq^3-\cdots}}}}\;.
\end{equation}

\subsection{Paths of bounded height}\label{sec:bounded}
Area-weighted Motzkin paths in a
slit were solved in terms of $q$-orthogonal polynomials by Owczarek and Prellberg
\cite[Section~5]{OP10} and, with boundary markers, by Polychronakos \cite{Poly22}; the
formulas below are the Riordan case in our notation. Truncating the continued fraction
at level $k\ge1$ one obtains the generating function $F^{[k]}$ of paths of height at most
$k$; for $k=0$ one has $F^{[0]}=1$. We write $F^{[k]}=R^{(k)}_1/R^{(k)}_0$, where
\begin{equation}\label{eq:R}
R^{(k)}_{k+1}=1,\qquad R^{(k)}_k=1-yq^k,\qquad
R^{(k)}_h=(1-yq^h)R^{(k)}_{h+1}-xq^{2h+1}R^{(k)}_{h+2}\quad(0\le h<k),
\end{equation}
with the factor $1-yq^0$ replaced by $1$ at $h=0$. Expanding this recurrence one recovers
the standard interpretation of the convergents in terms of matchings, which also goes
back to \cite{Flajolet80}. Namely, $R^{(k)}_h$ is the generating polynomial of
monomer-dimer configurations on the path graph with vertices $h,\dots,k$, where a monomer
on the vertex $v$ has weight $-yq^v$ and a dimer on the edge $\{v,v+1\}$ has weight
$-xq^{2v+1}$.\footnote{No monomer is allowed on the vertex $0$, which reflects the absence
of horizontal steps on the axis.} Since every occupied vertex $v$ contributes $q^v$, one
can write, for $1\le h\le k$,
\begin{equation}\label{eq:match}
R^{(k)}_h=\sum_{S\subseteq\{h,\dots,k\}}q^{\sum S}\prod_{I}m_{|I|}(x,y),
\qquad m_r(x,y)=\sum_{d=0}^{\lfloor r/2\rfloor}\binom{r-d}{d}(-x)^d(-y)^{r-2d},
\end{equation}
where the product runs over the maximal runs $I$ of consecutive integers in $S$, and
$m_r$ stands for the matching polynomial of the path with $r$ vertices. At the boundary
$h=0$ we use $R^{(k)}_0=R^{(k)}_1-xqR^{(k)}_2$.

At $x=y=1$ the exponential growth rate of the number of paths of height at most $k$ is
$1/q^{(k)}_0$, where $q^{(k)}_0$ denotes the smallest positive zero of $R^{(k)}_0$. One
finds
\[
1/q^{(k)}_0=2,\quad 2.2469796\ldots,\quad 2.2516428\ldots,\quad 2.2516611\ldots\qquad(k=1,2,3,4).
\]
Paths of height one contribute $x(x+y)^{n-1}$ at area $n\ge1$, which explains the first
value. The rapid convergence to the limit $1/q_0=2.2516612\ldots$ will be explained in
Theorem~\ref{thm:height}.

\subsection{The closed form}
Let us now take $k\to\infty$. For each fixed $h\ge1$ one finds from \eqref{eq:R} that
$R^{(k)}_h\to A(q^h)$, where
\begin{equation}\label{eq:Afe}
A(z)=(1-yz)A(zq)-xqz^2A(zq^2),\qquad A(0)=1 .
\end{equation}
We usually suppress the dependence on $x,y,q$ and write $A(z)$ for $A(z;x,y;q)$. At the
boundary one has $R^{(k)}_0\to A(q)-xqA(q^2)$. Comparing coefficients, the solution of
\eqref{eq:Afe} is
\[
A(z)=\sum_{n=0}^{\infty}\frac{(-1)^nq^{\binom n2}p_n(x,y;q)}{(q;q)_n}\,z^n,
\]
where the polynomials $p_n$ are determined by
\begin{equation}\label{eq:pn}
p_0=1,\qquad p_1=y,\qquad p_n=y\,p_{n-1}-x(1-q^{n-1})\,p_{n-2}.
\end{equation}
Then $M_h=A(q^{h+1})/A(q^h)$ and $F=1/(1-xqM_1)$, i.e.
\begin{equation}\label{eq:intro-closed}
F(x,y;q)=\frac{A(q)}{A(q)-xq\,A(q^2)} .
\end{equation}
Equivalently, $1/F=y+A(1)/A(q)$. The identity \eqref{eq:intro-closed} holds as a formal
power series in $q$, and by the following lemma the quotient also gives the meromorphic
continuation of $F$ to the unit disc.

\begin{lemma}\label{lem:analytic}
For fixed complex $x,y$, the series $A(z;x,y;q)$ is entire in $z$ and holomorphic in
$q$ for $|q|<1$. For each $h\ge1$, the continuants $R^{(k)}_h$ converge to $A(q^h)$
locally uniformly in this disc. In particular, \eqref{eq:intro-closed} defines a
meromorphic function of $q$ there.
\end{lemma}

\begin{proof}
Fix $0<r<1$. The recurrence \eqref{eq:pn} gives $|p_n|\le K^n$ for $|q|\le r$,
with $K$ depending only on $x,y$. Also
$|(q;q)_n|\ge\prod_{j\ge1}(1-r^j)>0$. The factor $q^{\binom n2}$ therefore ensures
local uniform convergence of the series for $A$ in $(z,q)$.

For the continuants, ignore the exclusion constraints in the matching expansion.
The sum of the absolute weights of all configurations on the infinite path is bounded by
\[
\prod_{v\ge h}\bigl(1+|y|r^v+|x|r^{2v+1}\bigr)<\infty.
\]
The weights of configurations involving vertices beyond $k$ tend to zero uniformly on
$|q|\le r$. Hence the finite continuants converge locally uniformly. Their formal limit,
already identified above, is $A(q^h)$. The denominator in \eqref{eq:intro-closed}
is holomorphic and equals $1$ at $q=0$, which proves the last assertion.
\end{proof}

\begin{remark}\label{rem:hermite}
Write $x=\alpha\beta$ and $y=\alpha+\beta$. Then the solution of \eqref{eq:pn}
takes the form
\[
p_n=\sum_{k=0}^n\qb nk\alpha^{n-k}\beta^k,
\]
which is a homogeneous form of the continuous $q$-Hermite polynomial of Rogers: one has
$p_n=x^{n/2}H_n(y/(2\sqrt{x})\mid q)$ for $x\ne0$, with its polynomial extension at
$x=0$. Moreover, one can write
\[
A(z)=(\alpha z;q)_\infty\;{}_1\phi_1\!\left(\begin{matrix}0\\ \alpha z\end{matrix};\,q,\,\beta z\right),
\]
which is a $q$-Bessel type function, see e.g.\ \cite{GR04}. At apparent singularities
of the product representation, the identity is understood by analytic continuation.
\end{remark}

\subsection{Comparison with the literature}\label{sec:comparison}
We now compare \eqref{eq:Afe}, \eqref{eq:pn} and \eqref{eq:intro-closed} with the
known results. The passage from the nonlinear equation \eqref{eq:fe} to the linear
$q$-difference equation \eqref{eq:Afe} is the linearisation method of Prellberg and Brak
\cite[Section~4]{PB95}. They write the solution of a $q$-Riccati equation as a
ratio $H(qx)/H(x)$, see Eqs.~(4.1) to (4.3) there, and for staircase polygons they obtain
\[
S(a,b;q)=b\left[\frac{T(qa)}{T(a)}-1\right],\qquad
T(a)=\sum_{n\ge0}\frac{(-qa)^nq^{\binom n2}}{(q;q)_n(qb;q)_n}
={}_1\phi_1\!\left(\begin{matrix}0\\ qb\end{matrix};\,q,\,qa\right),
\]
see \cite[Eqs.~(4.6) to (4.9)]{PB95} and \cite[Eqs.~(9), (10)]{OP19}. By the dictionary
\eqref{eq:dictionary} this gives $F$ as well. In our notation, with $x=ab$ and $y=a+b$,
Remark~\ref{rem:hermite} gives $A(q)=(bq;q)_\infty T(a)$, so that the denominators of the
two representations agree up to an infinite product.

The equation \eqref{eq:Afe} itself is Eq.~(4.2) of Owczarek and Prellberg \cite{OP09}. In
their notation it reads $H(Z)+(Z-1)H(qZ)+qZ^2v^2H(q^2Z)=0$, and for $y\ne0$ one has
$A(z)=H(yz)$ with $v^2=x/y^2$. Their coefficients $d_n$, defined in
\cite[Eqs.~(4.5), (4.6)]{OP09}, are related to ours by $p_n=y^nd_n$, and \eqref{eq:pn} is
their three-term recurrence. Finally, the double sum for $A$ which follows from
Remark~\ref{rem:hermite},
\[
A(z)=\sum_{n\ge0}(-z)^nq^{\binom n2}\sum_{k=0}^{n}
\frac{\alpha^{n-k}\beta^{k}}{(q;q)_{n-k}(q;q)_k},
\]
is the secular determinant $F_\infty$ of Polychronakos for paths without a ceiling
\cite[Eq.~(4.33)]{Poly22}. There the area of a step is defined in the same way as in
Section~\ref{sec:def}, the up and down steps have weight $\mathsf z$ and the horizontal
steps have weight $\mathsf z_h=\mathsf z(\omega+\omega^{-1})$. With $x=\mathsf z^2$ and
$y=\mathsf z_h$, i.e.\ $\alpha=\mathsf z\omega$ and $\beta=\mathsf z\omega^{-1}$, one has
\[
A(\zeta;x,y;q)=F_\infty(\zeta\mathsf z,\zeta\mathsf z_h;q),
\]
so that $A(1)$ is the determinant itself and $A(q^h)$ is the determinant with both
weights multiplied by $q^h$. Then \eqref{eq:Afe} at $z=1$ is the expansion
\cite[Eq.~(3.16)]{Poly22} at infinite height, and the Motzkin generating function
$F/(1-yF)=A(q)/A(1)$ is \cite[Eq.~(3.12)]{Poly22}.

Therefore the closed form \eqref{eq:intro-closed} is a restatement of known results in a
notation adapted to the Riordan boundary condition. What we use from it below is the
following: the meromorphic continuation of Lemma~\ref{lem:analytic}, the ratios
$M_h=A(q^{h+1})/A(q^h)$ at all levels, which enter the height estimate of
Section~\ref{sec:limit}, and the partition expansion of $A(q^h)$.

\begin{remark}\label{rem:quiver}
Since the exponent of $q$ in the above double sum is quadratic in $(n-k,k)$, the series
$A$ can be read as the generating series of the symmetric quiver with adjacency matrix
$\left(\begin{smallmatrix}1&1\\1&1\end{smallmatrix}\right)$, with the variables
$\alpha zq^{-1/2}$ and $\beta zq^{-1/2}$, in the conventions of \cite{PSS18,SS25}. This is
an identity of formal series only, and we do not know a knot invariant related to Riordan
paths.
\end{remark}

For $y=0$, i.e.\ $\beta=-\alpha$, the closed form becomes the Rogers-Ramanujan type
identity
\begin{equation}\label{eq:dyck}
F(x,0;q)=\frac{\sum_{k\ge0}(-x)^kq^{k(2k+1)}/(q^2;q^2)_k}{\sum_{k\ge0}(-x)^kq^{k(2k-1)}/(q^2;q^2)_k},
\end{equation}
in agreement with \cite{OP12,FS09}. Finally, taking $k\to\infty$ in \eqref{eq:match} one
obtains a second interpretation of the auxiliary series: for $h\ge1$, $A(q^h)$ enumerates
partitions into distinct parts at least $h$, with each maximal run of $r$ consecutive
parts weighted by $m_r(x,y)$. We will need this interpretation in Section~\ref{sec:asym}.

\section{Asymptotics and a linear recurrence}\label{sec:asym}

In this section we determine the growth of the numbers $r_n$ and obtain a recurrence for
them. The point of departure is the decomposition of a path into its \emph{primitive}
components, i.e.\ the pieces between consecutive returns to the axis. Every nonempty
Riordan path decomposes uniquely into primitive paths, which touch the axis only at their
endpoints. At $x=y=1$ their generating function is
\[
g(q)=\sum_{P\ \text{primitive}}q^{\area(P)}=q+q^2+q^3+2q^4+3q^5+5q^6+\cdots.
\]
Therefore $F(1,1;q)=1/(1-g)$ and, by \eqref{eq:intro-closed}, $g=qA(q^2)/A(q)$. Each
primitive component contributes one return to the axis, including the final one, so
marking the returns by $u$ one obtains $F(u;q)=1/(1-ug)=F/(u+(1-u)F)$.

\begin{theorem}\label{thm:asym}
Let $\rho$ be the radius of convergence of $g$. The equation $g(q)=1$ has a unique root
$q_0\in(0,\rho)$, which is also the smallest positive root of $A(q)=qA(q^2)$ at
$x=y=1$. For some $\theta<1$,
\[
r_n=C\,q_0^{-n}\big(1+O(\theta^n)\big),\qquad C=\frac{1}{q_0\,g'(q_0)},
\]
with
\[
q_0=0.44411654605086\ldots,\quad q_0^{-1}=2.25166121121160\ldots,\quad C=0.34315827064\ldots
\]
\end{theorem}

\begin{proof}
The series $g$ has nonnegative coefficients and a positive radius of convergence, since
a path of area $n$ has length at most $2n$. By Lemma~\ref{lem:analytic}, $g$ is
meromorphic in $|q|<1$. The primitive
paths $UH^jD$ give $g(t)\ge t/(1-t)$ wherever both sides converge, so $\rho\le1$. If
$\rho<1$, Pringsheim's theorem together with meromorphicity implies that $\rho$ is a pole
and $g(t)\to\infty$ as $t\uparrow\rho$. If $\rho=1$, the same divergence follows from the
lower bound. Since $g$ is strictly increasing on $[0,\rho)$, it reaches $1$ at a unique
point $q_0<\rho$.

For $|q|\le q_0$ one has $|g(q)|\le g(|q|)\le1$. On $|q|=q_0$, equality in the triangle
inequality requires the terms of degrees $1$ and $2$ to have the same argument, and their
positive coefficients force $q=q_0$. Thus $1-g$ has a unique zero in the closed disc, and
this zero is simple because $g'(q_0)>0$. Analyticity in a larger disc and isolation of
zeros give an exponentially smaller remainder after subtraction of the simple pole, and
the residue gives $C=1/(q_0g'(q_0))$.

It remains to rule out a cancellation in the quotient for $g$. We display the base parameter of $A$ explicitly. If, for some $0<t<1$, both $A(t;1,1;t)$ and $A(t^2;1,1;t)$
vanished, the recurrence for $B_h=A(t^h;1,1;t)$,
\[
B_h=(1-t^h)B_{h+1}-t^{2h+1}B_{h+2},
\]
would force $B_h=0$ for every $h\ge1$, which contradicts $B_h\to A(0;1,1;t)=1$.
Consequently a zero of $A(t;1,1;t)$ cannot cancel in $g(t)$, so $A(t;1,1;t)>0$ for
$0\le t<\rho$. On this interval the denominator is $A(q)(1-g(q))$, and its first positive
zero is $q_0$.
\end{proof}

The leading asymptotics is already accurate at modest area;
namely, $r_{22}/(Cq_0^{-22})=1+4.8722\cdot10^{-7}$. A further positive pole is found
numerically at $q_1=0.77091704183\ldots$, and the argument principle applied numerically
on the circles $|q|=0.6,\,0.7,\,0.8$ gives $1,1,2$ zeros of $A(q)-qA(q^2)$. These
computations suggest that any $\theta\in(q_0/q_1,1)$ is admissible in
Theorem~\ref{thm:asym}; we do not use this sharper, uncertified estimate. We do not know closed forms for
$q_0$ and $C$; the Dyck constants $q_D=0.6629014851\ldots$ and $C_D=0.3377611503\ldots$
recorded in OEIS~A143951 \cite{OEIS} are likewise only known numerically. For positive
weights $x,y$ the same argument applies whenever the primitive generating function reaches
$1$ strictly inside its radius of convergence, which holds near $(x,y)=(1,1)$.

\subsection{A recurrence for \texorpdfstring{$r_n$}{rn}}
Let us now come back to the partition interpretation of Section~\ref{sec:comparison}. We write
$A(q)|_{x=y=1}=\sum_n\nu_nq^n$ and $A(q^2)|_{x=y=1}=\sum_n\nu'_nq^n$. Then $\nu_n$ counts
partitions of $n$ into distinct parts, with each maximal run of $r$ consecutive parts
weighted by $m_r(1,1)=\sum_d(-1)^{r-d}\binom{r-d}d$, and $\nu'_n$ counts the same
partitions with the additional restriction that every part is at least $2$. The run
weights turn out to be periodic, namely $m_r(1,1)=1,-1,0$ for $r\equiv0,1,2\pmod3$,
respectively. The following simple cancellation explains this periodicity.

\begin{lemma}\label{lem:invol}
Write a perfect monomer-dimer cover of the path with $r$ vertices as a word in the
letters $M$ and $D$, with sign $(-1)^{\#\text{letters}}$. The map exchanging a leading
$D$ with a leading $MM$, and fixing the words with neither prefix, is an involution which
reverses the sign on its nonfixed pairs. Its fixed points are the words $MDw$, together
with $M$ and the empty word. Hence $m_r(1,1)=m_{r-3}(1,1)$ for $r\ge3$, with the initial
values $1,-1,0$.
\end{lemma}

\begin{theorem}\label{thm:rrec}
Let $r_0=1$, set $\nu'_{-1}=0$, and let $d_n=\nu_n-\nu'_{n-1}$ for $n\ge0$. Then
\[
r_n=\nu_n-\sum_{k=1}^{n}d_k\,r_{n-k},\qquad n\ge1,
\]
where $\nu_n=\sum_\lambda(-1)^{\#\{\text{runs of length}\equiv1\ (\mathrm{mod}\ 3)\}}$,
the sum being over partitions $\lambda$ of $n$ into distinct parts with no run of length
$\equiv2\pmod3$, and $\nu'_n$ is the same sum over partitions with parts $\ge2$. The
first values are
\begin{align*}
(\nu_n)_{n\ge0}&=1,-1,-1,-1,0,0,2,1,2,2,1,0,1,-2,-2,-3,-3,-5,-3,-5,-3,\dots\\
(\nu'_n)_{n\ge0}&=1,0,-1,-1,-1,-1,0,0,1,2,2,2,3,2,1,1,0,-2,-2,-4,-5,\dots\\
(d_n)_{n\ge0}&=1,-2,-1,0,1,1,3,1,2,1,-1,-2,-1,-5,-4,-4,-4,-5,-1,-3,1,\dots
\end{align*}
\end{theorem}

\begin{proof}
This is the identity $F(1,1;q)\,(A(q)-qA(q^2))=A(q)$ written out coefficientwise.
\end{proof}

Lemma~\ref{lem:invol} and Theorem~\ref{thm:rrec} are related to the work of
Polychronakos \cite{Poly22} as follows. With $x=\alpha\beta$ and $y=\alpha+\beta$ the
run weights are
\[
m_r(x,y)=(-1)^r\,\frac{\alpha^{r+1}-\beta^{r+1}}{\alpha-\beta},
\]
and for $\alpha=z\omega$, $\beta=z\omega^{-1}$ this is the factor
$(1-\omega^{2(r+1)})/(1-\omega^2)$ of the occupation-number expansion
\cite[Eqs.~(4.34), (4.35)]{Poly22}, up to a monomial. For $\omega$ a root of unity these
weights are periodic in $r$ and vanish periodically, see \cite[Eq.~(4.37)]{Poly22}; the
point $x=y=1$ is the case $\omega=e^{i\pi/3}$ of period three. Thus the signed partition
expansion behind Theorem~\ref{thm:rrec} is a reformulation of that determinant expansion.
Lemma~\ref{lem:invol} gives a bijective proof of the periodicity, and the theorem records
the resulting recurrence for the fixed-area counts.

The coefficients of the recurrence are small compared with
$r_n$, since their absolute values are bounded by partition counts; for example,
$|\nu_n|\le1167$ for $n\le120$, whereas $r_{120}\approx10^{42}$.

\section{Limit laws}\label{sec:limit}

In this section we describe a typical Riordan path of large area. Such a path looks like a long sequence of small primitive components, and the statistics we are
interested in are sums over the components. The point of departure is again the
decomposition into primitive paths. Since $g(q_0)=1$, one can assign the probability
$q_0^{\area(P)}$ to each primitive path $P$; this defines a probability distribution on
primitive paths, which we call the Boltzmann distribution. Let $N$ be the area of a
Boltzmann primitive path and let $R$ be an additive statistic, namely its number of
returns, of horizontal steps or of up steps. One has $\mathbb E N=q_0g'(q_0)=1/C$, i.e.\ the constant $C$ of Theorem~\ref{thm:asym} is the inverse of the mean area
of a primitive component.

Let us first recall what is known about fixed-area ensembles. The perimeter of a
staircase polygon chosen uniformly among the polygons of area $n$ is asymptotically
Gaussian, see \cite[Chapter~IX]{FS09} and Section~3.6 of the survey of Richard
\cite{Richard09}; the proof uses the ratio of two $q$-Bessel functions and the
perturbation of a simple pole, which is also our tool in Theorem~\ref{thm:gauss}. In terms
of the dictionary \eqref{eq:dictionary} that result concerns a single polygon with
$a=b=1$, i.e.\ the coefficients of $G(1,2;q)$, whereas we consider sequences of primitive
paths at $x=y=1$, i.e.\ the coefficients of $F(1,1;q)$. So the ensembles and the constants
are different, but the method is the same. Moreover, a primitive Riordan path of area $n$
is the same as a composition of $n$ whose first and last parts are equal to $1$ and whose
adjacent parts differ by at most one; the parts are the heights of the interior vertices.
Such objects belong to the locally restricted compositions of Bender and Canfield
\cite{BC05,BC09}, who proved, in a general setting, a central limit theorem for the number
of parts and the order $\sqrt{\log n}$ for the largest part when the differences of
adjacent parts are bounded. Thus the Gaussian laws and the scale of the height obtained
below are expected from these general results. The much larger literature on
paths of fixed length or polygons of fixed perimeter, where the area has an Airy-type
limit \cite{Richard09}, concerns a different ensemble and serves here only as a context.

\subsection{Additive statistics}
We first consider the statistics which are additive over the components. The
following theorem says that they behave like sums of independent random variables, and
that the constants are the ones of the classical renewal-reward theorem.

\begin{theorem}\label{thm:gauss}
Let a Riordan path of area $n$ be chosen uniformly at random, and let $X_n$, $Y_n$, $Z_n$
be its numbers of returns to the axis, of horizontal steps and of up steps. Each of these
is asymptotically Gaussian. Namely, for any one of them, denoted by $W_n$,
\[
\mathbb E W_n=\mu n+O(1),\qquad
\operatorname{Var}(W_n)=\sigma^2 n+O(1),\qquad
\frac{W_n-\mu n}{\sigma\sqrt n}\ \xrightarrow{\ d\ }\ \mathcal N(0,1),
\]
where
\begin{equation}\label{eq:renewal}
\mu=\frac{\mathbb ER}{\mathbb EN},\qquad \sigma^2=\frac{\operatorname{Var}(R-\mu N)}{\mathbb EN}>0 .
\end{equation}
Numerically,
\[
\begin{array}{lll}
X_n:& \mu_X=C\approx0.343158270645,& \sigma_X^2\approx0.344199446374,\\
Y_n:& \mu_Y\approx0.365093862590,& \sigma_Y^2\approx0.292149839727,\\
Z_n:& \mu_Z\approx0.431620789070,& \sigma_Z^2\approx0.225725860430.
\end{array}
\]
For the returns one has $\sigma_X^2=\operatorname{Var}(N)/(\mathbb EN)^3$.
\end{theorem}

\begin{proof}
Let $g(v;q)$ be the generating function of primitive paths with the statistic marked by
$v$. Then the bivariate generating function is $1/(1-g(v;q))$, i.e.\ we are dealing with
the so-called supercritical sequence schema of Flajolet and Sedgewick
\cite[Chapter~IX]{FS09}. Choose $r>q_0$ and $\varepsilon>0$ with
$(1+\varepsilon)r<\rho$. Each statistic satisfies $0\le R\le N$, so the marked series is
dominated by $g((1+\varepsilon)r)$ for $|q|\le r$, $|v|\le1+\varepsilon$, and is
therefore jointly analytic for $|q|<r$, $|v|<1+\varepsilon$. The simple
dominant pole persists for $v$ near $1$, with uniform asymptotics of the coefficients,
for the following reason.
By the proof of Theorem~\ref{thm:asym} and the isolation of zeros one can choose $r$
such that $q_0$ is the only zero of $1-g(1;q)$ in the closed disc $|q|\le r$. Then
$|1-g(1;q)|\ge\delta$ on the circle $|q|=r$ for some $\delta>0$, and by continuity there
is a neighbourhood $V$ of $v=1$ such that $|g(v;q)-g(1;q)|<\delta/2$ for $v\in V$ and
$|q|=r$. By Rouch\'e's theorem, for every $v\in V$ the function $1-g(v;q)$ has exactly one
zero $q(v)$ in the disc. Since $\partial_qg(1;q_0)=g'(q_0)>0$, the implicit function
theorem shows that $q(v)$ is analytic and the zero is simple, after shrinking $V$ if
necessary. Subtracting the pole at $q(v)$ and applying Cauchy's formula on the common
contour $|q|=r$, where $|1-g(v;q)|\ge\delta/2$, one finds
\[
[q^n]\frac{1}{1-g(v;q)}=c(v)\,q(v)^{-n}+O(r^{-n}),\qquad
c(v)=\frac{1}{q(v)\,\partial_qg(v;q(v))},
\]
uniformly for $v\in V$. Shrinking $V$ once more one has $|q(v)|\le r'<r$, so that the
error term is exponentially small relative to the main term. The same argument applies
to several marks. Then the quasi-powers theorem of Hwang \cite[Chapter~IX]{FS09} gives a Gaussian law with
$\mu=-q'(1)/q(1)$ and $\sigma^2=-q''(1)/q(1)-q'(1)/q(1)+(q'(1)/q(1))^2$, where $q(v)$
is the root of $g(v;q(v))=1$ near $q(1)=q_0$, provided that $\sigma^2\ne0$. Differentiating
$g(v;q(v))=1$ twice at $v=1$ and writing the derivatives of $g$ as Boltzmann moments one
obtains \eqref{eq:renewal}. The variance is positive, since $R-\mu N$ is not almost surely constant. Indeed, the primitive paths
$UD$, $UHD$ and $UUDD$ have $(N,R)=(1,1),(2,1),(4,1)$ for returns, $(1,0),(2,1),(4,0)$
for horizontal steps and $(1,1),(2,1),(4,2)$ for up steps, and in each case $R-\mu N$
takes at least two values.
\end{proof}

The mean number of returns per unit area coincides with the
prefactor $C$ of Theorem~\ref{thm:asym}, and the mean length of a path of area $n$
is $(2\mu_Z+\mu_Y)n+O(1)\approx1.228\,n$.\footnote{Exact moments at $n=300$, divided by
$n$, give $(0.346502,0.342381)$, $(0.364715,0.291206)$ and $(0.434149,0.224821)$ for the
(mean, variance) of $X_n,Y_n,Z_n$, in agreement with the $O(1/n)$ corrections.}

\begin{corollary}\label{cor:joint}
Let $\mathbf W_n=(X_n,Y_n,Z_n)^T$ and
$\boldsymbol\mu=(\mu_X,\mu_Y,\mu_Z)^T$. For a Boltzmann primitive path, write
$\mathbf R=(1,\#H,\#U)^T$. Then
\[
\frac{\mathbf W_n-n\boldsymbol\mu}{\sqrt n}
\ \xrightarrow{\ d\ }\ \mathcal N_3(0,\Sigma),\qquad
\operatorname{Cov}(\mathbf W_n)=n\Sigma+O(1),
\]
where the matrix
\begin{equation}\label{eq:joint-cov}
\Sigma=\frac{\mathbb E\big[(\mathbf R-\boldsymbol\mu N)
(\mathbf R-\boldsymbol\mu N)^T\big]}{\mathbb EN}
\end{equation}
is positive definite. In the order $(X,Y,Z)$, its numerical value is
\[
\Sigma\approx
\begin{pmatrix}
 0.34419945 & -0.03898214 & 0.26024597\\
-0.03898214 &  0.29214984 & -0.11542887\\
 0.26024597 & -0.11542887 & 0.22572586
\end{pmatrix}.
\]
\end{corollary}

\begin{proof}
Mark the three statistics by $\mathbf v=(v_1,v_2,v_3)$ in the primitive series
$g(\mathbf v;q)$. Each component of $\mathbf R$ is at most $N$, so joint analyticity
follows by choosing $r>q_0$ and $\varepsilon>0$ with
$(1+\varepsilon)^3r<\rho$. As in the proof of Theorem~\ref{thm:gauss}, the simple pole
persists at an analytic root $q(\mathbf v)$ near $q_0$, with coefficient asymptotics
which are uniform for $\mathbf v$ in a neighbourhood of $\mathbf 1$. Consequently,
for $\mathbf s$ near zero,
\[
\mathbb E e^{\mathbf s^T\mathbf W_n}
=\frac{c(e^{\mathbf s})}{C}
\left(\frac{q_0}{q(e^{\mathbf s})}\right)^n
\bigl(1+O(\theta^n)\bigr),
\]
where $c$ is analytic, $c(\mathbf1)=C$, and $\theta<1$. Differentiating
$g(e^{\mathbf s};q(e^{\mathbf s}))=1$ gives the gradient $\boldsymbol\mu$ and
the Hessian \eqref{eq:joint-cov} of $\log(q_0/q(e^{\mathbf s}))$ at zero.
The Taylor expansion at $\mathbf s=i\mathbf t/\sqrt n$ gives the joint Gaussian limit;
differentiation gives the covariance estimate.

To check nondegeneracy, suppose
$a+b\,\#H+c\,\#U=dN$ for every primitive path. Applying this relation to
$UD$, $UHD$, $UUDD$ and $UUHDD$ gives
\[
a+c=d,\qquad a+b+c=2d,\qquad a+2c=4d,\qquad a+b+2c=6d.
\]
These equations imply $a=b=c=d=0$. Thus no nonzero linear combination of
$\mathbf R-\boldsymbol\mu N$ has zero variance, and $\Sigma$ is positive definite.
\end{proof}

\subsection{The height}
We now turn to the height $H_n$, which is not additive. The height of a path is the maximum of the heights of its
components, and a primitive component of height larger than $k$ is very rare under the
Boltzmann distribution, since the smallest such path is the pyramid $U^{k+1}D^{k+1}$ of
area $(k+1)^2$. Therefore the height of a path of area $n$ is determined by the balance
between the number of components, which is of order $n$, and this small probability. To
make this precise, for $k\ge1$ let $g^{[k]}$ be the generating function of primitive
paths of height at most $k$, and let $q^{(k)}_0$ be the positive root of $g^{[k]}=1$
within its disc of convergence. We set $\lambda_k=\log(q^{(k)}_0/q_0)$ and
$\tau_k=1-g^{[k]}(q_0)$, so that $\tau_k$ is the Boltzmann probability that a primitive
path has height greater than $k$. The following theorem gives an exact formula for
$\tau_k$ and the resulting law of the height.

For a single primitive path of fixed area, the largest-part theorem of Bender and
Canfield \cite{BC05} gives the scale $\sqrt{\log n}$. The theorem below gives the
height distribution in the full Riordan ensemble.
The concentration of the
maximum of independent integer-valued random variables on two adjacent integers is also
a known phenomenon. It goes back to Anderson \cite{Anderson70} and holds when the ratio
of consecutive tail probabilities tends to zero, see Sethuraman \cite{Seth03} and
Ottolini \cite{Ott20}. In our case $\tau_{k+1}/\tau_k\sim q_0^{2k+3}\to0$, so that the
two-height concentration of Corollary~\ref{cor:two-heights} is an instance of this
mechanism. What we add is the following: the exact product formula and the constant in
the tail \eqref{eq:tau}, an approximation of the distribution function which is uniform
in the threshold $k$ under the fixed-area conditioning, where the number of components
is random and the components are not independent, and the explicit identification of the
two heights.

\begin{theorem}\label{thm:height}
Let $M_h=A(q^{h+1})/A(q^h)$ and let $M^{(k)}_h$ be its truncation at height $k$. At
$x=y=1$ one has, for $k\ge1$,
\begin{equation}\label{eq:tau}
\tau_k=q_0^{(k+1)^2}M_{k+1}(q_0)
\prod_{h=1}^{k}M_h(q_0)M^{(k)}_h(q_0)
\sim\frac{q_0^{(k+1)^2}}{A(q_0)^2},
\end{equation}
and
\[
\lambda_k=C\tau_k\bigl(1+O(k^2\tau_k)\bigr).
\]
There exist $k_0\in\mathbb N$, $0<\theta<1$ and constants $c_k\to C$ such that, uniformly
in $k\ge k_0$,
\[
\mathbb P(H_n\le k)=\frac{c_k}{C}e^{-\lambda_kn}+O(\theta^n).
\]
Consequently, with $\Lambda=C/A(q_0)^2=3.9586573854\ldots$,
\[
\sup_{k\in\mathbb Z_{\ge0}}
\left|\mathbb P(H_n\le k)-\exp\!\left(-\Lambda n q_0^{(k+1)^2}\right)\right|
\longrightarrow0\qquad(n\to\infty),
\]
and
\[
H_n=\sqrt{\frac{\log n}{\log(1/q_0)}}+O_{\mathbb P}(1).
\]
\end{theorem}

The proof, which is based on an exact telescoping formula for $\tau_k$, is somewhat
technical and is given in Appendix~\ref{app:proof}.

\begin{corollary}\label{cor:two-heights}
Put
\[
b_n=\sqrt{\frac{\log(\Lambda n)}{\log(1/q_0)}},\qquad
m_n=\left\lfloor b_n+\tfrac12\right\rfloor.
\]
Then $\mathbb P\bigl(H_n\in\{m_n-1,m_n\}\bigr)\to1$ as $n\to\infty$.
For any $t>0$, if $(n_j)_{j\ge1}$ is a sequence of positive integers such that
$\Lambda n_j q_0^{j^2}\to t$, then
\[
\mathbb P(H_{n_j}=j-1)\longrightarrow e^{-t},
\qquad
\mathbb P(H_{n_j}=j)\longrightarrow 1-e^{-t}.
\]
\end{corollary}

\begin{proof}
Write $a=\log(1/q_0)>0$. Since $|m_n-b_n|\le\tfrac12$,
\[
b_n^2-(m_n-1)^2\ge b_n-\tfrac14,\qquad
(m_n+1)^2-b_n^2\ge b_n+\tfrac14
\]
for all sufficiently large $n$. In the approximation of Theorem~\ref{thm:height},
the exponent $\Lambda n q_0^{(k+1)^2}=\exp\{a[b_n^2-(k+1)^2]\}$ therefore tends
to infinity at $k=m_n-2$ and to zero at $k=m_n$. Hence
$\mathbb P(H_n\le m_n-2)\to0$ and $\mathbb P(H_n\le m_n)\to1$.

For the subsequence statement, one may take $n_j$ to be the nearest positive integer
to $(t/\Lambda)q_0^{-j^2}$. The condition on $n_j$ gives
$b_{n_j}^2=j^2+(\log t)/a+o(1)$, so $m_{n_j}=j$ for all sufficiently large $j$.
Theorem~\ref{thm:height} applied at $k=j-1$ gives
$\mathbb P(H_{n_j}\le j-1)\to e^{-t}$. The two-height concentration then gives
the asserted probabilities.
\end{proof}

\begin{remark}
The double-exponential form in Theorem~\ref{thm:height} describes the
distribution at integer thresholds only and should not be interpreted as a continuous
Gumbel limit. Indeed, $(H_n+1)^2-L_n$ with $L_n=\log(\Lambda n)/\log(1/q_0)$ is not
tight: choosing integers $n_m$ with $L_{n_m}=m^2+m+\tfrac12+o(1)$, every integer square
is at distance at least $m+\tfrac12-o(1)$ from $L_{n_m}$.
\end{remark}

Numerically, one finds $\lambda_k=0.1185211$, $2.08134\cdot10^{-3}$,
$8.14655\cdot10^{-6}$ and $5.82080\cdot10^{-9}$ for $k=1,\dots,4$, and exact
bounded-height counts give the probabilities in Table~\ref{tab:height}.

At area $1500$, the probability of height exactly three is about $0.9431$.
The slow growth and two-height concentration differ sharply from the square-root height
scale of uniformly chosen Motzkin paths of fixed length.

\begin{table}[tb]
\centering
\caption{Height probabilities for a random Riordan path of area $n$, from exact
bounded-height counts.}\label{tab:height}
\smallskip
\begin{tabular}{r@{\qquad}c@{\qquad}c@{\qquad}c}
\toprule
$n$ & $\mathbb P(H_n\le2)$ & $\mathbb P(H_n\le3)$ & $\mathbb P(H_n>4)$\\
\midrule
300 & 0.5451536770 & 0.9976892919 & $1.598915753\cdot10^{-6}$\\
600 & 0.2919739476 & 0.9952539517 & $3.345151784\cdot10^{-6}$\\
1500 & 0.0448558995 & 0.9879835406 & $8.583841582\cdot10^{-6}$\\
\bottomrule
\end{tabular}
\end{table}

\section{Concluding remarks}

We determined the asymptotics of the number of Riordan paths of fixed area, the joint
Gaussian law for the additive statistics and the law of the height, using the known
closed form of the generating function and the decomposition into primitive paths. The
leading term of the tail of the height distribution is fixed by the area $(k+1)^2$ of the
smallest path reaching height $k+1$, and the uniform estimate implies the concentration
on two adjacent heights.

The path decomposition and the continued fraction extend to horizontal steps
$H_\ell=(\ell,0)$ with integer $\ell\ge1$, forbidden on the axis; the case $\ell=2$ gives
Schr\"oder-type paths. Such a step at height $h$ has area $\ell h$. Writing
$F_\ell^\uparrow=F_\ell(xq^2,yq^\ell;q)$, the functional equation takes the form
\[
F_\ell-1=xqF_\ell^\uparrow F_\ell+yq^\ell F_\ell^\uparrow(F_\ell-1),
\]
and the continued fraction has $1-yq^{\ell h}$ in place of $1-yq^h$. The corresponding
auxiliary function satisfies
\[
A_\ell(z)=(1-yz^\ell)A_\ell(qz)-xqz^2A_\ell(q^2z),\qquad A_\ell(0)=1.
\]
For general $\ell$ the $q$-Hermite representation requires a separate analysis. At $x=y=1$ the growth constants for $\ell=1,2,3,4$ are $2.2516612$,
$1.8656543$, $1.7182811$ and $1.6413284$; they decrease to the Dyck value $1.5085198\ldots$. To see this, we denote by
$g_\ell$ and $g_D$ the generating functions of primitive paths with steps $H_\ell$ and of
primitive Dyck paths at $x=y=1$, and by $q_\ell$ and $q_D$ the positive roots of
$g_\ell=1$ and $g_D=1$. Increasing $\ell$ decreases the weight $q^{\ell h}$ of every
horizontal step, so that $g_\ell(r)$ decreases and $q_\ell$ increases with $\ell$. By the
analogue of \eqref{eq:skel}, a primitive Dyck skeleton with $m$ up steps has $2m-1$
interior vertices, all of positive height, and each of them carries a factor
$1/(1-r^{\ell h})\le1/(1-r^\ell)$. Since the area of the skeleton is at least $2m-1$, one
obtains
\[
g_D(r)\le g_\ell(r)\le g_D\!\left(\frac{r}{1-r^\ell}\right)
\]
whenever the right-hand side converges. The first inequality gives $q_\ell\le q_D$. For a
fixed $r<q_D$ one has $r/(1-r^\ell)\to r$ as $\ell\to\infty$, so the second inequality
gives $g_\ell(r)<1$ and therefore $q_\ell>r$ for all sufficiently large $\ell$. Hence
$q_\ell\to q_D$.

Several questions remain. The signed partition recurrence in Theorem~\ref{thm:rrec}
suggests a direct sign-reversing involution on suitable pairs of paths and partitions.
For the additive statistics, local limit laws and quantitative error estimates would
refine Corollary~\ref{cor:joint}. It would be interesting to obtain similar uniform height estimates for other
fixed-area ensembles, e.g.\ for Motzkin paths with a weight for the steps on the axis and
for paths with several jump sizes. It also remains to understand whether the quiver form
of Remark~\ref{rem:quiver} has a meaning beyond the algebraic identity.

\subsection*{Acknowledgements}
Large language models were used in the literature search, computer-assisted checks and
preparation of the manuscript. The original derivation of Section~\ref{sec:limit} and
Appendix~\ref{app:proof} was obtained entirely with the assistance of Claude (Anthropic). ChatGPT (OpenAI) assisted with
subsequent mathematical and editorial refinements, including the joint Gaussian and
two-height corollaries, and with independent numerical checks. The work of Ilmar
Gahramanov is partially supported by the Istanbul Integrability and Stringy
Topics Initiative (istringy.org).

\appendix
\section{The polynomials \texorpdfstring{$S_6,\dots,S_{10}$}{S6,...,S10}}\label{app:poly}
Here we list the polynomials $S_6,\dots,S_{10}$; terms are grouped by decreasing total
degree.
\begin{align*}
S_6&=x^6+5x^5y+10x^4y^2+10x^3y^3+5x^2y^4+xy^5+3x^4+6x^3y+3x^2y^2+x^2y\\
S_7&=x^7+6x^6y+15x^5y^2+20x^4y^3+15x^3y^4+6x^2y^5+xy^6\\
   &\quad+4x^5+12x^4y+12x^3y^2+4x^2y^3+2x^3y+2x^2y^2+x^3\\
S_8&=x^8+7x^7y+21x^6y^2+35x^5y^3+35x^4y^4+21x^3y^5+7x^2y^6+xy^7\\
   &\quad+5x^6+20x^5y+30x^4y^2+20x^3y^3+5x^2y^4+3x^4y+6x^3y^2+3x^2y^3+3x^4+3x^3y+x^2y^2\\
S_9&=x^9+8x^8y+28x^7y^2+56x^6y^3+70x^5y^4+56x^4y^5+28x^3y^6+8x^2y^7+xy^8\\
   &\quad+6x^7+30x^6y+60x^5y^2+60x^4y^3+30x^3y^4+6x^2y^5\\
   &\quad+4x^5y+12x^4y^2+12x^3y^3+4x^2y^4+6x^5+12x^4y+8x^3y^2+2x^2y^3+2x^3y+x^3\\
S_{10}&=x^{10}+9x^9y+36x^8y^2+84x^7y^3+126x^6y^4+126x^5y^5+84x^4y^6+36x^3y^7+9x^2y^8+xy^9\\
   &\quad+7x^8+42x^7y+105x^6y^2+140x^5y^3+105x^4y^4+42x^3y^5+7x^2y^6\\
   &\quad+5x^6y+20x^5y^2+30x^4y^3+20x^3y^4+5x^2y^5\\
   &\quad+10x^6+30x^5y+33x^4y^2+16x^3y^3+3x^2y^4+6x^4y+6x^3y^2+x^2y^3+3x^4+2x^3y
\end{align*}
The numbers of paths of area $n$ with $r=1,2,\dots$ returns are, for $n=1,\dots,8$:
$1$; $1,1$; $1,2,1$; $2,3,3,1$; $3,6,6,4,1$; $5,11,13,10,5,1$; $8,20,27,24,15,6,1$;
$13,36,54,55,40,21,7,1$.

\section{Explicit formulas for the coefficients}\label{app:profile}

In this appendix we give explicit formulas for the coefficients of $S_n$. Deleting the horizontal steps of a Riordan path leaves its
Dyck \emph{skeleton}. Conversely, one can insert an arbitrary run of horizontal steps at
each skeleton vertex $v$ of positive height $h(v)$. Each inserted step has weight
$yq^{h(v)}$, and therefore
\begin{equation}\label{eq:skel}
F=\sum_{D\ \mathrm{Dyck}}x^{\#U(D)}q^{\area(D)}\prod_{v}\frac1{1-yq^{h(v)}},
\end{equation}
where the product runs over the vertices of $D$ of positive height. For fixed $m$, the
coefficient $F_m=[x^m]F$ is a rational function of $q$ whose denominator divides
$\prod_{h=1}^m(1-yq^h)^{m+1-h}$. For example, $F_1=q/(1-yq)$ and
$F_2=\frac{q^2}{(1-yq)^2}+\frac{q^4}{(1-yq)^2(1-yq^2)}$. In particular, the paths of
height one contribute exactly $x(x+y)^{n-1}$ to $S_n$, which is the leading row visible
in Appendix~\ref{app:poly}.

In order to obtain a positive formula for all coefficients, we will need also the
following profiles. Theorem~\ref{thm:profile} below is a
specialisation of the results of Gan, Ouvry and Polychronakos \cite{GOP22}. The Dyck
skeleton count is the lowest-floor case of \cite[Eq.~(18)]{GOP22}, and the Motzkin
profile formulas of \cite[Sections~5.2 and 5.3]{GOP22} count periodic paths and paths
starting from a given floor with prescribed numbers of up and horizontal steps at each
level. Restricting their product to excursions with no horizontal steps on the lowest
floor and passing from horizontal-step numbers to vertex numbers one obtains the product
of Theorem~\ref{thm:profile}, which can be written equivalently as
\[
\prod_{h=1}^{H}\frac{(t_h-1)!}{(t_h-u_{h-1}-u_h)!\,u_h!\,(u_{h-1}-1)!}\,.
\]
We include a short direct proof in order to make the fixed-area constraint explicit. For
a path $P$, let $t_h$ be the number of its interior vertices at
height $h$, and let $u_h$ be the number of its up steps from height $h$ to $h+1$. Recall that the area is given by \eqref{eq:vertex}. If $P$ has height $H$,
its up-profile $(u_0,\dots,u_{H-1})$ is a composition of $\#U(P)$, and its skeleton has
$v_h=u_{h-1}+u_h$ vertices at each height $1\le h\le H$, where $u_H=0$.

\begin{theorem}\label{thm:profile}
Let $u=(u_0,\dots,u_{H-1})$ be a composition and let $t=(t_1,\dots,t_H)$ be a sequence of
positive integers, and set $u_H=0$. Here a binomial coefficient is zero when its lower
argument exceeds its nonnegative upper argument. The number of Riordan paths with
up-profile $u$ and vertex profile $t$ is
\[
\prod_{h=1}^{H}\binom{u_{h-1}+u_h-1}{u_h}\binom{t_h-1}{u_{h-1}+u_h-1}.
\]
Consequently,
\[
F=1+\sum_{u}x^{|u|}\prod_{h=1}^{H}\binom{u_{h-1}+u_h-1}{u_h}\Big(\frac{q^h}{1-yq^h}\Big)^{u_{h-1}+u_h},
\]
where the sum runs over all nonempty compositions $u$ and $H$ denotes the number of parts.
For $m\ge1$, the number of paths of area $n$ with $m$ up steps and $j$ horizontal steps
is
\[
c(n,m,j)=\sum_{\substack{u\models m,\ t\\ \sum_ht_h=2m-u_0+j,\ \sum_hh\,t_h=n}}
\ \prod_{h=1}^{H}\binom{u_{h-1}+u_h-1}{u_h}\binom{t_h-1}{u_{h-1}+u_h-1}.
\]
\end{theorem}

\begin{proof}
We first count the Dyck skeletons with profile $u$. At level $h$, the $u_h$
excursions above height $h$ are distributed among the $u_{h-1}$ excursions rising from
height $h-1$. This is a weak composition into $u_{h-1}$ parts, counted by
$\binom{u_{h-1}+u_h-1}{u_h}$, and applying this construction at successive levels one
obtains the first factor.

Next, at height $h$, one distributes $t_h-v_h$ horizontal steps among the $v_h$ skeleton
vertices; there are $\binom{t_h-1}{v_h-1}$ choices, which gives the second factor. The
area is then determined by \eqref{eq:vertex}. Since the skeleton has $u_0$ primitive
components, exactly $u_0-1$ of its interior vertices lie on the axis, and therefore it
has $2m-u_0$ vertices of positive height. Inserting $j$ horizontal steps gives
$\sum_{h=1}^{H}t_h=2m-u_0+j$, which proves the formula for $c(n,m,j)$. Summing over the
insertions at each height one obtains the generating function, where the term $1$
represents the empty path.
\end{proof}

\section{Proof of Theorem~\ref{thm:height}}\label{app:proof}

\begin{proof}[Proof of Theorem~\ref{thm:height}]
We first prove the formula for $\tau_k$. Write
$T_k(q)=g(q)-g^{[k]}(q)$ and $\delta_h=M_h-M^{(k)}_h$. Subtracting the recursions for
$M_h$ and $M^{(k)}_h$, with $M^{(k)}_{k+1}=0$, one finds
\[
\delta_h=q^{2h+1}M_hM^{(k)}_h\delta_{h+1},\qquad
\delta_{k+1}=M_{k+1}.
\]
Since $g=qM_1$, iteration gives
\[
T_k(q)=q^{(k+1)^2}B_k(q),\qquad
B_k(q)=M_{k+1}(q)\prod_{h=1}^{k}M_h(q)M^{(k)}_h(q).
\]
The exponent $1+\sum_{h=1}^k(2h+1)=(k+1)^2$ is precisely the area of the
pyramid of height $k+1$. To make the uniformity explicit, we fix $r$ with $q_0<r<\rho$; recall that
$\rho\le1$. At $x=y=1$ the series $M_h$ and $M^{(k)}_h$ have nonnegative coefficients,
and lifting a path can only increase its area, so that coefficientwise
$M^{(k)}_h\le M_h$ and $M_h(r)\le M_1(r)=g(r)/r=:L<\infty$. Hence
\[
|M_h(q)|\le L,\qquad |M^{(k)}_h(q)|\le L\qquad\text{for }|q|\le r
\]
and all $1\le h\le k$, and all these functions are analytic in this disc. The recursion
$M_h(1-q^h-q^{2h+1}M_{h+1})=1$ and its truncated analogue show that they do not vanish
there, and writing them in the form $M_h-1=M_h\,(q^h+q^{2h+1}M_{h+1})$ one obtains
\[
|M_h(q)-1|\le(L+L^2)\,r^h,\qquad |M^{(k)}_h(q)-1|\le(L+L^2)\,r^h
\qquad\text{for }|q|\le r,
\]
uniformly in $k\ge h$. Moreover, for each fixed $h$ the coefficients of $M^{(k)}_h$
increase to those of $M_h$, so that $M^{(k)}_h\to M_h$ uniformly on $|q|\le r$. Since the
bounds are summable in $h$ and do not depend on $k$, the products converge uniformly on
$|q|\le r$, the product over the truncated factors converges to the product over the
full ones, and by Cauchy's estimates the same holds for the derivatives on any smaller
disc. Since
\[
\prod_{h=1}^{\infty}M_h(q)
=\lim_{H\to\infty}\frac{A(q^{H+1})}{A(q)}=\frac1{A(q)},
\]
one obtains $B_k(q)\to A(q)^{-2}$ locally uniformly. Evaluating at $q_0$ one gets
\eqref{eq:tau}, and logarithmic differentiation gives
\begin{equation}\label{eq:tail-derivative}
T_k'(q_0)=\tau_k\left(\frac{(k+1)^2}{q_0}+O(1)\right).
\end{equation}

Next, let us compare the roots $q^{(k)}_0$ and $q_0$. The coefficients of $g^{[k]}$
increase to those of $g$, which gives uniform convergence on every closed disc strictly
inside $|q|<\rho$. Choose $r\in(q_0,\rho)$ such that $q_0$ is the only zero of
$1-g$ in $|q|\le r$. By Rouch\'e's theorem, for all sufficiently large $k$ the function
$1-g^{[k]}$ has exactly one zero in this disc. It is the positive simple root
$q^{(k)}_0$, and $q^{(k)}_0\to q_0$. Put $\Delta_k=q^{(k)}_0-q_0$. The derivatives
$(g^{[k]})'$ are uniformly bounded below near $q_0$ on the real axis, and the second
derivatives are uniformly bounded there. The mean value theorem gives
$\Delta_k=O(\tau_k)$. Taylor expansion and \eqref{eq:tail-derivative} then yield
\[
\tau_k=(g^{[k]})'(q_0)\Delta_k+O(\Delta_k^2),\qquad
(g^{[k]})'(q_0)=g'(q_0)+O(k^2\tau_k).
\]
Thus $\Delta_k=\tau_k/g'(q_0)\,(1+O(k^2\tau_k))$, and expanding $\log(1+\Delta_k/q_0)$
one obtains the estimate for $\lambda_k$.

The uniform estimate for the probability is obtained in the same way as in
Theorem~\ref{thm:asym}. On $|q|=r$, $|1-g^{[k]}(q)|$ is bounded below uniformly in large
$k$. Subtracting the simple pole and applying Cauchy's formula one finds
\[
r_n^{[k]}=c_k(q^{(k)}_0)^{-n}+O(r^{-n}),\qquad
c_k=\frac1{q^{(k)}_0(g^{[k]})'(q^{(k)}_0)}\longrightarrow C,
\]
uniformly in $k$, and it remains to divide by the asymptotic formula for $r_n$.

Finally, let us prove the distributional approximation. Put $a_k=\Lambda q_0^{(k+1)^2}$.
We have $\lambda_k/a_k\to1$ and $c_k/C\to1$. For each fixed finite set of $k$, both the
probabilities and $e^{-na_k}$ tend to zero; indeed $q^{(k)}_0>q_0$, and the
bounded-height generating function is analytic in a disc of radius larger than $q_0$. For
large $k$ one uses the uniform pole estimate and
\[
\sup_{t\ge0}|e^{-(1+\epsilon)t}-e^{-t}|\longrightarrow0
\quad\text{as }\epsilon\to0.
\]
Splitting the supremum into these two ranges one obtains the claim; the case $k=0$ is
immediate, since $\mathbb P(H_n\le0)=0$ for $n\ge1$. For the last statement, let
$b_n=\sqrt{\log(\Lambda n)/\log(1/q_0)}$. At $k=\lfloor b_n\rfloor-2$ the exponential
approximation tends to zero, whereas at $k=\lfloor b_n\rfloor+1$ it tends to one, which
proves the $O_{\mathbb P}(1)$ bound.
\end{proof}


\begin{thebibliography}{99}
\bibitem{OP12} A.~L.~Owczarek and T.~Prellberg, Enumeration of area-weighted Dyck paths with
  restricted height, Australas. J. Combin. \textbf{54} (2012), 13--18.
\bibitem{PB95} T.~Prellberg and R.~Brak, Critical exponents from nonlinear functional
  equations for partially directed cluster models, J. Stat. Phys. \textbf{78} (1995),
  701--730.
\bibitem{Poly22} A.~P.~Polychronakos, Length and area generating functions for
  height-restricted Motzkin meanders, Phys. Rev. E \textbf{105} (2022), 024102.
\bibitem{Gan25} L.~Gan, Lattice random walks and quantum A-period conjecture,
  SciPost Phys. \textbf{19} (2025), 053.
\bibitem{GOP22} L.~Gan, S.~Ouvry and A.~P.~Polychronakos, Combinatorics of generalized Dyck and
  Motzkin paths, Phys. Rev. E \textbf{106} (2022), 044123.
\bibitem{OP21} S.~Ouvry and A.~P.~Polychronakos, Hamiltonian and exclusion statistics
  approach to discrete forward-moving paths, Phys. Rev. E \textbf{104} (2021), 014143.
\bibitem{KRSS19} P.~Kucharski, M.~Reineke, M.~Sto\v si\'c and P.~Su\l kowski, Knots-quivers
  correspondence, Adv. Theor. Math. Phys. \textbf{23} (2019), 1849--1902.
\bibitem{PSS18} M.~Panfil, M.~Sto\v si\'c and P.~Su\l kowski, Donaldson-Thomas invariants,
  torus knots, and lattice paths, Phys. Rev. D \textbf{98} (2018), 026022.
\bibitem{SS25} M.~Sto\v si\'c and P.~Su\l kowski, Torus knots and generalized Schr\"oder paths,
  Nuclear Phys. B \textbf{1012} (2025), 116814.
\bibitem{DS24} D.~\DJ or\dj evi\'c and M.~Sto\v si\'c, Lattice paths and quiver generating
  series with higher level generators, arXiv:2408.01832 (2024).
\bibitem{DP26} A.~Dwivedi and R.~Pichai, Double twist knots and lattice paths,
  arXiv:2605.02786 (2026).
\bibitem{JTY24} C.~Ji, Q.~Tang and C.~Yang, Schr\"oder paths, their generalizations and
  knot invariants, arXiv:2407.20010 (2024).
\bibitem{Stosic24} M.~Sto\v si\'c, Generalized knots-quivers correspondence,
  J. Knot Theory Ramifications \textbf{34} (2025), 2550053.
\bibitem{KN25} P.~Kucharski and D.~Noshchenko, Knot-quiver correspondence: a brief
  review, arXiv:2505.05668 (2025).
\bibitem{GM20} I.~Gahramanov and E.~T.~Musaev, Integrability properties of Motzkin
  polynomials, J. Math. Phys. \textbf{61} (2020), 033509.
\bibitem{AM26} F.~Aydogmus and M.~Mullahasanoglu, Arithmetic selection rules in
  dispersionless Hamiltonian systems, arXiv:2608.11179 (2026).
\bibitem{Mul23} M.~Mullahasanoglu, Liouville integrable binomial Hamiltonian system,
  J. Phys. Conf. Ser. \textbf{2667} (2023), 012041.
\bibitem{Richard09} C.~Richard, Limit distributions and scaling functions, in
  \emph{Polygons, polyominoes and polycubes}, Lecture Notes in Phys. \textbf{775},
  Springer, Dordrecht, 2009, 247--299.
\bibitem{OP09} A.~L.~Owczarek and T.~Prellberg, Exact solution of the discrete
  $(1+1)$-dimensional RSOS model with field and surface interactions, J. Phys. A
  \textbf{42} (2009), 495003.
\bibitem{OP10} A.~L.~Owczarek and T.~Prellberg, Exact solution of the discrete
  $(1+1)$-dimensional RSOS model in a slit with field and wall interactions, J. Phys. A
  \textbf{43} (2010), 375004.
\bibitem{OP19} A.~L.~Owczarek and T.~Prellberg, Exact solution of pulled, directed vesicles
  with sticky walls in two dimensions, J. Math. Phys. \textbf{60} (2019), 033301.
\bibitem{FS09} P.~Flajolet and R.~Sedgewick, \emph{Analytic combinatorics}, Cambridge
  University Press, Cambridge, 2009.
\bibitem{BC05} E.~A.~Bender and E.~R.~Canfield, Locally restricted compositions I.
  Restricted adjacent differences, Electron. J. Combin. \textbf{12} (2005), \#R57.
\bibitem{BC09} E.~A.~Bender and E.~R.~Canfield, Locally restricted compositions II.
  General restrictions and infinite matrices, Electron. J. Combin. \textbf{16} (2009),
  \#R108.
\bibitem{Anderson70} C.~W.~Anderson, Extreme value theory for a class of discrete
  distributions with applications to some stochastic processes, J. Appl. Probab.
  \textbf{7} (1970), 99--113.
\bibitem{Seth03} J.~Sethuraman, A clustering law for some discrete order statistics,
  J. Appl. Probab. \textbf{40} (2003), 226--241.
\bibitem{Ott20} A.~Ottolini, Oscillations for order statistics of some discrete processes,
  J. Appl. Probab. \textbf{57} (2020), 703--719.
\bibitem{OEIS} OEIS Foundation Inc., The On-Line Encyclopedia of Integer Sequences,
  \url{https://oeis.org/A143951}.
\bibitem{Bu23} A.~J.~Bu, Explicit generating functions for the sum of the areas under Dyck
  and Motzkin paths (and for their powers), Discrete Math. Lett. \textbf{14} (2024), 1--6.
\bibitem{Merlini03} D.~Merlini, Generating functions for the area below some lattice paths,
  Discrete Math. Theor. Comput. Sci. Proc. \textbf{AC} (2003), 217--228.
\bibitem{Flajolet80} P.~Flajolet, Combinatorial aspects of continued fractions,
  Discrete Math. \textbf{32} (1980), 125--161.
\bibitem{GR04} G.~Gasper and M.~Rahman, \emph{Basic hypergeometric series}, 2nd ed.,
  Cambridge University Press, Cambridge, 2004.
\end{thebibliography}
\end{document}